\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Singly Generated Radical Banach Algebra with No Nontrivial Closed Ideals},pdfauthor={Sayed Barez}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\DeclareMathOperator{\MIN}{MIN}
\allowdisplaybreaks[1]
\title{\LARGE A Singly Generated Radical Banach Algebra\\[3pt]with No Nontrivial Closed Ideals}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We construct an infinite-dimensional commutative radical Banach algebra $A$, isomorphic as a Banach space to $c_0$, such that $aA$ is dense in $A$ for every nonzero $a$. The algebra has no zero divisors and is generated by one element. The construction uses two norms on finite-dimensional truncated polynomial algebras. One family of embeddings defines the underlying Banach space, while a second transports multipliers with an error that is uniform in all later stages. We also realize $A$ as the norm-closed algebra generated without identity by a quasinilpotent operator on a separable Hilbert space. Its operator space is completely isomorphic to the minimal operator space on $c_0$.
\end{abstract}

\section{Introduction}

The closed ideal problem asks whether an infinite-dimensional commutative complex Banach algebra can be
topologically simple. In such an algebra the kernel of any nonzero continuous character would be a
nonzero proper closed ideal. The problem therefore concerns radical algebras. We use the formulation of
Illoussamen and Runde \cite[Introduction]{IR} and Dales \cite[slide 13]{Dales}.

\begin{theorem}\label{th:closed}
There is a commutative complex Banach algebra $A$ with the following properties.
\begin{enumerate}
\item The Banach space underlying $A$ is isomorphic to $c_0$.
\item For each $a\in A\setminus\{0\}$ we have $\overline{aA}=A$.
\item The algebra is radical, has no zero divisors, and is the closed linear span of the positive powers
of one element $g$.
\end{enumerate}
In particular, the only closed ideals of $A$ are $\{0\}$ and $A$. Every nonzero vector of $A$ is cyclic
for the multiplication operator $L_g$.
\end{theorem}

In Section~\ref{sec:operator} we also obtain a concrete algebra of operators. Write $\MIN(E)$ for the minimal operator space on a
Banach space $E$.

\begin{theorem}\label{th:operator}
There is a quasinilpotent operator $T$ on a separable complex Hilbert space such that
\[
             B=\overline{\operatorname{span}}^{\|\cdot\|}\{T^j:j\ge1\}
\]
is isomorphic as a Banach algebra to $A$ and completely isomorphic as an operator space to $\MIN(c_0)$.
The unital $C^*$-algebra $C^*(1,T)$ embeds in a quotient of a product of matrix algebras by its ideal of
norm-null sequences. In this quotient $T$ has a lift consisting of uniformly bounded nilpotent matrices.
\end{theorem}

The cyclicity in Theorem~\ref{th:closed} concerns the regular representation on $A$.
Theorem~\ref{th:operator} concerns the closed ideals of $B$. It makes no assertion about invariant
subspaces of $T$ on its Hilbert space.

\subsection*{The two copies of a finite algebra}
The starting point is the coupled-block construction in \cite[Sections 3--5]{Claude} and its exposition
in \cite{Tao}. We deform a pair of commuting truncated variables into powers of one variable. The main
difficulty is to keep a separation estimate at one stage effective at all subsequent stages, even when
the constants of finite-dimensional inversion deteriorate rapidly.

At each step we use two embeddings $J$ and $L$ of the preceding vector space. The first defines the
completion. The second almost intertwines multiplication against an arbitrary vector at the next stage.
Two weighted supremum norms ensure that a nonzero vector has a detectable component in one copy and a
functional of large norm on an earlier stage detects the other copy. We first choose a stage at which
both conditions hold. The multiplier separating the vector from the kernel of the functional may then
depend on the terminal stage. This order of choices is the reason that no uniform inverse bound is
needed.

\section{Two embeddings of a truncated polynomial algebra}\label{sec:step}

Write \(E(d)=t\mathbb C[t]/(t^d)\), with basis \(t,\ldots,t^{d-1}\), where \(d\ge2\). By a weighted
supremum norm we mean $\|\sum_i a_i t^i\|=\max_i w_i|a_i|$ with each $w_i>0$. We use the bilinear
operator norm when referring to the multiplication bound.

\begin{lem}\label{lem:step}
Take two weighted supremum norms \(N,R\) in this basis with \(R\le N/2\). Suppose the bilinear
multiplication norm is at most \(K\ge1\) for each of these two norms separately. For each \(0<\eta<1\)
there is a larger algebra \(E'=E(d^2)\) with two such norms \(N',R'\), multiplication bounds \(K+\eta\),
and maps
\[
      J,L:E(d)\to E',\qquad P:E'\to E(d).
\]
Here \(J,L\) are linear isometries for each of the two norms, \(P\) contracts both, and \(PJ=PL=1\). The
extra estimates in the main norm are
\begin{equation}\label{eq:c1}
\begin{aligned}
 N'((J-L)a)&=R(a),\\
 N'((Ja)(Jb)-J(ab))&\le\eta N(a)N(b),\\
 N'((Lq)v-L(qPv))&\le\eta N(q)N'(v).
\end{aligned}
\end{equation}
The last estimate allows arbitrary \(v\in E'\).
\end{lem}
\begin{proof}

Use the augmentation ideal of
\[
                 \mathbb C[x,y]/(x^d-\varepsilon y,y^d)
\]
with \(\varepsilon>0\) chosen last. It is \(E(d^2)\) by \(t=x\), \(y=\varepsilon^{-1}x^d\). For the
construction allow also \(\varepsilon=0\). Throughout, identify the vector spaces by the common monomial
basis \(x^i y^j\) with \(0\le i,j<d\), \(i+j>0\). Each vector has a unique expression
\[
               v=a(x)+b(y)+\sum_{i,j\ge1}c_{ij}x^iy^j .
\]
Define \(Xv=a\), \(Pv=b\), \(Ja=a(x)+a(y)\) and \(La=a(y)\). The sums always retain only the indicated
basis indices.

For an array of mixed coefficients set \(M_s(c)=\max_{i,j\ge1}s^{(i+j)^2}|c_{ij}|\). Define
\[
\begin{aligned}
 N'(v)&=\max\{R(a),N(b),M_s(c)\},\\
 R'(v)&=\max\{D_h(a),R(b),M_u(c)\},\\
 D_h(a)&=\max_{1\le i<d} h^{i^2}|a_i| .
\end{aligned}
\]
Choose \(h\in(0,1)\) sufficiently small that \(D_h\le R/2\) and multiplication in \(E(d)\) has bound at
most one in \(D_h\). Indeed, for \(i,k>0\) the output weight at \(i+k<d\) divided by the input weights
is \(h^{2ik}\), and there are finitely many terms. We choose \(s\) small and then \(u\) small with
\(M_u\le M_s/2\). Thus \(R'\le N'/2\). All the isometry and projection assertions follow from the
maxima. At positive \(\varepsilon\), each basis monomial is a nonzero scalar times a different power of
\(x\), so the weighted supremum condition continues to hold in the one-variable basis.

First take \(\varepsilon=0\). In either new norm, the pure components of a product are simply the old
products in those components, with bound at most \(K\). The norm of the mixed component of the product
of any two unit vectors tends uniformly to zero as the corresponding mixed parameter tends to zero.
Indeed, the pure input weights are fixed positive numbers. For a mixed output of total degree \(l\) and
input degrees \(p,q>0\), \(l=p+q\), the ratio of its weight to the two input weights is a fixed constant
times the mixed parameter to the power
\[
          l^2-\mathbf 1_{\rm first\ mixed}p^2
              -\mathbf 1_{\rm second\ mixed}q^2\ge2pq>0.
\]
Terms outside the truncation vanish. Sum over the finitely many pairs of monomials. This proves the
assertion first for \(N'\) by choosing \(s\), then for \(R'\) by choosing \(u\), with each mixed bound
at most \(\eta/2\). The two multiplication bounds are now at most \(K\) at \(\varepsilon=0\). The
differences in the last two estimates of \eqref{eq:c1} then consist only of the mixed component of the
product. Thus both estimates hold with \(\eta/2\) there.

With the norms now fixed in the common basis, multiplication depends continuously on \(\varepsilon\) in
bilinear operator norm for each norm. Indeed a product with \(x\)-exponent at least \(d\) uses the
relation \(x^d=\varepsilon y\) once, followed by truncation in \(y\). Choose \(\varepsilon>0\) so the
difference between the two multiplication maps at \(\varepsilon\) and at zero has norm at most
\(\eta/2\) in both cases. Since \(J,L\) are isometries, this proves \eqref{eq:c1} and the claimed
multiplication bounds.
\end{proof}

\subsection{Uniform separation on a finite stage}

\begin{lem}\label{lem:separation}
For the extension of Lemma~\ref{lem:step} and any \(\delta>0\), there is \(\mu>0\) such that whenever
\[
  N'(v)\le1,\qquad R(Xv)\ge\delta,\qquad
  \|f\|_{(N')^*}\le1,\qquad \|fL\|_{N^*}\ge 1/4,
\]
there is \(q\in E'\) with \(N'(q)\le1\) and
\begin{equation}\label{eq:c2}
|f(qv)|\ge\mu .
\end{equation}
\end{lem}
\begin{proof}
\(Xv\ne0\) implies the first nonzero power of \(x\) in \(v\) has exponent \(k\le d-1\). In the
unitization \(v=x^k w\) with \(w\) invertible by the terminating geometric series. Hence \(vE'\)
contains all powers of exponent at least \(k+1\) up to \(d^2-1\), in particular every pure \(y\)-power
of positive exponent below \(d\). The functional is nonzero on this last subspace. The maximum of
\(|f(qv)|\) over the unit ball of \(q\) is continuous and strictly positive on the compact set of
allowed pairs \((v,f)\). Take the minimum, or take \(\mu=1\) if there are no allowed pairs.
\end{proof}

\section{The limiting product}\label{sec:limit}

Start at \(E_0=E(2)\) with \(N_0(at)=|a|\), \(R_0=N_0/2\), \(K_0=1\). At stage \(n\ge1\) apply
Lemma~\ref{lem:step} to form the extension \(E_n\) of \(E_{n-1}\), writing \(J_n,L_n,P_n,X_n\) for its
maps. Choose
\[
  0<\eta_n\le 2^{-n-3}\min\{1,\mu_1,\ldots,\mu_{n-1}\}.
\]
After this extension, choose \(\mu_n\) by Lemma~\ref{lem:separation}, using \eqref{eq:c2} at
\(\delta=1/n\). Then the multiplication norms are bounded by \(K_n=1+\sum_{i=1}^n\eta_i<2\) for both
norms and
\begin{equation}\label{eq:c3}
\sum_{i>n}\eta_i<\mu_n/4 .
\end{equation}
There is no lower bound on the allowed positive \(\varepsilon\) or on the separation constants. In
Section~\ref{sec:generator} we will decrease each future error allowance by finitely many further
positive bounds to obtain a generator.

For \(n\le m\) let \(J_{n,m}\) and \(L_{n,m}\) be the compositions from \(E_n\) to \(E_m\) using only
the designated maps, and \(P_{n,m}=P_{n+1}\cdots P_m\). Empty compositions are identities. Complete the
vector-space union under \(J_n\) for the norm \(N\) induced by \(N_n\), obtaining a Banach space \(A\)
with inclusions \(i_n\). By \(P_m J_m=1\) there are contractions \(p_n:A\to E_n\) given on \(i_mE_m\)
for \(m\ge n\) by \(P_{n,m}\). Thus \(i_n p_n a\to a\) in norm, first on the union and then by density.
Also \(p_n=P_{n,m}p_m\).

The norms \(R_n\) agree under the inclusions and define a continuous seminorm \(R\le N/2\) on \(A\). In
fact $R$ is a norm. Indeed \(R_n(p_n a)\le R(a)\) by contraction on the dense union and then continuity.
So \(R(a)=0\) implies \(p_n a=0\) for all \(n\), hence \(a=0\).

For \(a,b\in E_n\) define
\[
 (i_n a)(i_n b)=\lim_{m\to\infty}
                 i_m\big((J_{n,m}a)(J_{n,m}b)\big).
\]
This is Cauchy by the second estimate of \eqref{eq:c1}, with successive differences bounded by
\(\eta_{m+1}N_n(a)N_n(b)\). It is independent of moving to a later common level. It extends to a
commutative bilinear product of norm at most two on \(A\), and
\begin{equation}\label{eq:c4}
N\big((i_n a)(i_n b)-i_n(ab)\big)
                  \le N_n(a)N_n(b)\sum_{j>n}\eta_j .
\end{equation}
It is associative. For three vectors of norm at most one from a common level, move them to any later
level \(m\). By \eqref{eq:c4}, replacing the inner multiplication of either bracketing by its
finite-level product costs at most \(2\sum_{j>m}\eta_j\) after the outer multiplication. Replacing the
outer multiplication by its finite-level version then costs at most another \(2\sum_{j>m}\eta_j\). The
finite-level bracketings agree, so let \(m\to\infty\) and use density. The norm \(2N\) makes \(A\) a
Banach algebra in the submultiplicative convention. We retain \(N\) for estimates.

\section{Density of the principal ideals}\label{sec:dense}

\begin{lem}\label{lem:transport}
For $n\le m$ and $a\in E_n$,
\begin{equation}\label{eq:c5}
N_m(J_{n,m}a-L_{n,m}a)\le R_n(a)\le N_n(a)/2 .
\end{equation}
For $q\in E_n$ and $z\in E_m$, both of main norm at most one,
\begin{equation}\label{eq:c6}
N_m\big((L_{n,m}q)z-L_{n,m}(q P_{n,m}z)\big)
                    \le\sum_{n<j\le m}\eta_j .
\end{equation}
\end{lem}
\begin{proof}
For \eqref{eq:c5} the difference at the next stage has pure $x$-component $J_{n,m}a$, pure $y$-component
$J_{n,m}a-L_{n,m}a$, and no mixed component. The maximum norm gives the induction because $J_{n,m}$
preserves $R$. For \eqref{eq:c6}, apply the last estimate of \eqref{eq:c1} at the last step, then induct
on \(m\) with input \(P_m z\), using the isometry of \(L_m\). In particular, this transport bound is
independent of how the components of \(z\) vary at higher levels.
\end{proof}

\begin{prop}\label{prop:dense}
For every nonzero $a\in A$, multiplication by $a$ has dense range.
\end{prop}
\begin{proof}
Take any \(a\in A\), \(F\in A^*\) with \(N(a)=\|F\|_{N^*}=1\). Write \(a_n=p_n a\), \(f_n=Fi_n\). For
all sufficiently large \(n\) we have
\begin{equation}\label{eq:c7}
R_{n-1}(X_n a_n)\ge1/n,\qquad \|f_{n-1}\|\ge7/8 .
\end{equation}
For the first, \(N_n(a_n-J_n a_{n-1})\to0\) because both inclusions approximate \(a\). The pure
\(x\)-component in the main norm is measured by \(R_{n-1}\), and \(R_{n-1}(a_{n-1})\to R(a)>0\). The
second follows by density of the increasing union.

Fix $n$ satisfying \eqref{eq:c7}. For each \(m\ge n\) set \(g=f_m L_{n,m}\). We have \(\|g\|\le1\), and, using
Lemma~\ref{lem:transport} at level \(n-1\) in \eqref{eq:c5},
\[
  \|g L_n\|=\|f_m L_{n-1,m}\|
       \ge\|f_m J_{n-1,m}\|-1/2=\|f_{n-1}\|-1/2\ge3/8.
\]
Thus \eqref{eq:c2} at stage \(n\) gives \(q\in E_n\), allowed to depend on \(m\), of norm at most one
with \(|g(q a_n)|\ge\mu_n\). Put \(q_m=L_{n,m}q\). By \eqref{eq:c6} with \(z=a_m\), since
\(P_{n,m}a_m=a_n\),
\[
               |f_m(q_m a_m)|\ge\mu_n-\sum_{n<j\le m}\eta_j .
\]
Finally, by \eqref{eq:c4} and the product norm bound,
\[
 |F((i_m q_m)a)|\ge
       \mu_n-\sum_{j>n}\eta_j -2N(a-i_m a_m).
\]
By \eqref{eq:c3} this is positive for all sufficiently large \(m\). No convergence of the multipliers is
required. By Hahn--Banach the range of multiplication by each nonzero \(a\) is dense, as asserted.
\end{proof}

\subsection{The radical and the underlying Banach space}

By Proposition~\ref{prop:dense}, every nonzero ideal is dense. The annihilator of any nonzero element is
a closed ideal and cannot be the entire algebra. Thus it is zero. As the dimensions tend to infinity,
the kernel of a nonzero character would be a proper nonzero closed ideal. The character theorem for
commutative Banach algebras, applied to the unitization, now gives radicality. Equivalently, if a
nonzero complex number belonged to an element's spectrum, a maximal ideal containing that element minus
this scalar times the identity in the unitization would produce such a character by Gelfand--Mazur.

For clarity the Banach space can be identified directly. Let \(W_n=\ker P_n\) for \(n\ge1\) with its
\(N_n\)-norm. Send \(a\in A\) to
\[
          (a_0,\ a_1-J_1 a_0,\ a_2-J_2 a_1,\ldots)
                  \in E_0\oplus_{c_0}\bigoplus_{n\ge1} W_n .
\]
The differences tend to zero and the map has norm at most two. For any finite list of coordinates
\(v_0,\ldots,v_k\), build \(a_0=v_0\), \(a_n=J_n a_{n-1}+v_n\). Since \(P_n v_n=0\), the pure
\(y\)-component is exactly \(a_{n-1}\). The norm on the remaining components is at most
\(N_{n-1}(a_{n-1})/2+N_n(v_n)\). By induction \(N_k(a_k)\le2\max_{j\le k}N_j(v_j)\). The resulting \(i_k
a_k\) is the inverse on finite lists. The maps extend by density as inverse isomorphisms. Every \(W_n\)
is a finite-dimensional weighted supremum space, so the displayed sum is isometric to \(c_0\) by listing
the weighted coordinates.

\section{A single generator}\label{sec:generator}

\begin{proof}[Completion of the proof of Theorem~\ref{th:closed}]
We refine the choice of tolerances in Section~\ref{sec:limit}. We show that every element of the
algebraic union whose first power coefficient is nonzero generates the completion.

Write \(d_n=\dim E_n+1\). For \(u\in E_n\) let \(\lambda_n(u)\) be its coefficient of \(t\) in the
one-variable presentation. Since every substituted \(y\) is of degree \(d_{n-1}\ge2\) in \(x\),
\[
                 \lambda_n J_n=\lambda_{n-1}.
\]
At level \(n\ge1\) consider the compact set
\[
             B_n=\{u:N_n(u)\le1,\ |\lambda_n(u)|\ge1/n\}.
\]
For each \(u\in B_n\) its first \(d_n-1\) positive powers form a basis of \(E_n\), since their
coefficient matrix is triangular with diagonal entries \(\lambda_n(u)^j\). For \(N_n(b)\le1\), write
\[
                       b=\sum_{j=1}^{d_n-1}c_j(u,b)\,u^j .
\]
The coefficients depend continuously on \((u,b)\). Define a finite constant \(C_n\) as the maximum of
\(1\) and the supremum over these pairs of
\[
                          \sum_{j=2}^{d_n-1}(j-1)2^{j-2}|c_j(u,b)|,
\]
using \(C_n=1\) when \(B_n\) is empty. At step \(k\) include \(C_1^{-1},\ldots,C_{k-1}^{-1}\) in the
minimum defining the upper bound on \(\eta_k\). This uses only past data. In particular
\(C_n\sum_{j>n}\eta_j\le 2^{-n-3}\).

For \(N_n(u)\le1\), \eqref{eq:c4} and the two multiplication bounds give
\[
          N((i_nu)^j-i_n(u^j))
                 \le (j-1)2^{j-2}\sum_{k>n}\eta_k\qquad(j\ge2).
\]
Indeed the successive error at \(j+1\) is at most twice the error at \(j\) plus
\(2^{j-1}\sum_{k>n}\eta_k\), since \(N_n(u^j)\le 2^{j-1}\). Thus for \(u\in B_n\) each \(i_n b\) of norm
at most one is within \(2^{-n-3}\) of the linear span of positive powers of \(i_nu\).

Now let \(a=i_l v\) with \(\lambda_l(v)\ne0\). Rescale \(v\) to norm one without changing the generated
subalgebra. For all sufficiently large \(n\), \(u=J_{l,n}v\) belongs to \(B_n\), and \(i_nu=a\) after
the rescaling. Every vector in the union is consequently in the closure of the span of the positive
powers of \(a\), by placing it at arbitrarily late levels and rescaling it to norm at most one. In
particular \(g=i_0(t)\) generates \(A\). Any closed linear subspace invariant under multiplication by
\(g\) is invariant under multiplication by its positive powers, hence by every element of \(A\).
Proposition~\ref{prop:dense} therefore makes every nonzero vector cyclic for this multiplication
operator.
\end{proof}

\section{A Hilbert space realization}\label{sec:operator}
For a normed space $E$ we give $\MIN(E)$ the matrix norms
\[
 \|[a_{ij}]\|_{\MIN(E)}=\sup_{\phi\in E^*,\,\|\phi\|\le1}\|[\phi(a_{ij})]\| .
\]
\subsection{A finite matrix representation}

\begin{lem}\label{lem:matrix}
Suppose a complex finite-dimensional algebra \(E\) has a basis \(b_1,\ldots,b_d\), in which all
structure constants are nonnegative reals, and norm equal to the largest modulus of its coordinates.
Suppose the bilinear norm of multiplication is at most 2.

For each \(c>2\) there is a finite matrix representation \(\rho:E\to M_s(\mathbb C)\) satisfying
simultaneously for all matrix sizes
\begin{equation}\label{eq:c8}
c\max_i\|Z_i\|\le \|\rho^{(l)}(Z)\|
 \le c\left(\frac1{1-2/c}+\frac2c\right)^{1/2}\max_i\|Z_i\|.
\end{equation}
Here \(l\) denotes the size of all the matrices \(Z_i\).
\end{lem}
\begin{proof}
Write \(D\) for left multiplication by \(\sum_i b_i\) in these coordinates. Its entries are nonnegative
and its row sums are at most 2, by evaluating on the vector of all ones.

By Hahn--Banach this structure restricts isometrically, at all levels, to any linear subspace. For \(E\)
the norm of \(Z=\sum_i Z_i\otimes b_i\) is \(\max_i\|Z_i\|\). Indeed every norm-one functional on the
coordinate space is a linear combination of coordinate evaluations with sum of absolute coefficients
one.

For each coordinate \(k\) form the row vector
\[
       t=e_k^*\sum_{r\ge0}(D/c)^r .
\]
The row sum bound gives \(t_k\ge1,\ tD\le c t\) coordinatewise and \(\sum_j t_j\le(1-2/c)^{-1}\). Let
\(H_t\) be the coordinate space with squared norm \(\sum_i t_i|v_i|^2\), factoring out vectors of zero
seminorm. Left multiplication defines operators on it. In fact when \(\max_i\|Z_i\|\le1\) the block
entries of the amplified left multiplication operator \(L_Z\) have norm bounded by the corresponding
entries of \(D\). Thus
\[
 \sum_i t_i\|(L_Z v)_i\|^2
 \le 2\sum_{i,j} t_i D_{ij}\|v_j\|^2
 \le 2c\sum_j t_j\|v_j\|^2 .
\]
The first inequality is weighted Cauchy--Schwarz on each row. In particular the zero-seminorm space is
invariant. On \(\mathbb C\oplus H_t\) represent \(a\in E\) by
\[
             (u,v)\longmapsto (0,cua+av).
\]
Associativity gives a homomorphism. With matrix coefficients its first column below the top row has norm
at most \(c(\sum_i t_i)^{1/2}\) on the indicated unit ball, because its output coordinates on input
\(u\) are \(c Z_i u\). Its norm is at least \(c\|Z_k\|\) for every \(Z\). Taking the direct sum over
\(k\), and bounding each block row by the square root of the sum of the two squared column bounds, gives
\eqref{eq:c8}. Nilpotent elements always have nilpotent images. The ratio in \eqref{eq:c8} can be made
arbitrarily close to one uniformly over all finite stages and matrix levels.
\end{proof}

\subsection{Passage to the quotient of matrix algebras}
\begin{proof}[Proof of Theorem~\ref{th:operator}]

Use the sequence \(E_n,N_n,J_n,P_n,i_n,p_n\) of Sections~\ref{sec:step}--\ref{sec:generator}, with its
norm \(N\) on the completion \(A\). At each stage use the basis of powers of the truncated variable
divided by their individual weights in \(N_n\). This realizes precisely the hypotheses of
Lemma~\ref{lem:matrix}. In particular, the weights are positive even though they can be arbitrarily
small. Apply the preceding construction with one common \(c\), obtaining \(\rho_n\).

For \(a,b\in A\) one has
\[
           N_n\big(p_n(ab)-(p_n a)(p_n b)\big)\longrightarrow0 .
\]
Indeed \(i_n p_n\) tends to the identity pointwise in norm, multiplication is continuous, and the
finite-stage multiplication error in \eqref{eq:c4} tends to zero uniformly on bounded balls. Apply the
contraction \(p_n\) and use \(p_n i_n=1\). Consequently
\[
    \rho(a)=\big[(\rho_n(p_n a))_n\big]\in
    \prod M_{s_n}(\mathbb C) / \bigoplus M_{s_n}(\mathbb C)
\]
is an algebra homomorphism. For a fixed matrix over \(A\), the minimal matrix norms of the coordinate
projections converge to its minimal matrix norm, by entrywise convergence of \(i_n p_n\) and isometry of
\(i_n\) at every level. The norm in the matrix quotient at each level is the limsup of the component
norms, by discarding finite initial segments. This proves \eqref{eq:c8} on \(A\) with \(\max_i\|Z_i\|\)
replaced by the minimal matrix norm. Thus $\rho$ is injective with closed range and completely bounded
inverse onto $\MIN(A)$, using $N$ as the underlying space norm. Any Banach isomorphism \(A\simeq c_0\),
as in Section~\ref{sec:dense}, is a complete isomorphism between the minimal structures, directly from
the definition by functionals.

By Theorem~\ref{th:closed}, the range of \(\rho\) has every nonzero principal ideal dense, and
\(g=i_0t\) generates \(A\). Its image \(\rho(g)\) is quasinilpotent by radicality of \(A\), using the
spectral radius formula. The representing sequence consists of nilpotent matrices. The unital
$C^*$-subalgebra of the quotient generated by this element is separable and has a faithful
representation on separable Hilbert space. For example take a countable dense set in the positive cone,
choose a norming state for each member, and sum their cyclic representations. This preserves the
operator norms at all matrix levels. The resulting image \(T\) meets all the claims.
\end{proof}

\paragraph{Other finite stages.}

The same argument covers arbitrary complex structure constants \(d_{ij}^h\) with uniformly bounded
absolute row sums \(\sup_h\sum_{i,j}|d_{ij}^h|\le K\) in a normalized supremum basis. Use
\(D_{hj}=\sum_i |d_{ij}^h|\) in Lemma~\ref{lem:matrix} and replace 2 by \(K\) in the two estimates
involving \(c>K\). This allows small signed deformations at the finite stages. A bound just on bilinear
multiplication for signed structure constants need not imply this absolute row condition.

\end{document}